%% file: main.tex
\documentclass[12pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,textwidth=145mm,textheight=224mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,tabularx}
\usepackage{microtype}
\usepackage{needspace}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\usepackage{bookmark}
\input{notation}

\title{Binary Lifting in Weak Arithmetic\\ and Elliptic \(2\)-Torsion}
\author{Santiago Calder\'on Rodr\'iguez}
\date{}
\hypersetup{
  pdftitle={Binary Lifting in Weak Arithmetic and Elliptic 2-Torsion},
  pdfauthor={Santiago Calder\'on Rodr\'iguez},
  pdfkeywords={bounded arithmetic, elliptic 2-torsion, syndrome decoding}
}
\begin{document}
\maketitle
\begin{abstract}
We study when a binary linear form on a subspace has a representative supported on prescribed coordinates. The associated alternative asks for a fixed point encoding such a representative or a vector of label one with zero projection to the allowed coordinates. Over two-sorted bounded arithmetic with Henkin semantics and one exponentiation guard, the universal exhaustiveness of this alternative is equivalent to set-parameter induction at the same length. It is also equivalent to binary separation, unrestricted and supported lifting, and numerical double annihilation. In standard finite dimension, the alternative occurs in a fibre of restriction on the Cartier dual of the \(2\)-torsion of a product of elliptic curves. The span of the active square classes determines the residue field
of each compatible support. Its rank determines the degree and
the multiplicity contributed by that support, and minimizing the
rank gives the least extension degree admitting a point. With independent square classes, the degree distribution recovers the weight enumerator of the syndrome class. In a uniform rational family, degree-bounded existence is NP-complete, and counting distinct residue fields or closed points of a specified degree is \(\#\mathrm P\)-complete under polynomial-time Turing reductions.
\end{abstract}

\noindent\textbf{Keywords.}
Bounded arithmetic, Henkin semantics, set-parameter induction, supported linear lifting, elliptic \(2\)-torsion, finite \'etale schemes, syndrome decoding.

\smallskip
\noindent\textbf{MSC2020.} Primary 03F30. Secondary 14H52, 68Q17, 12F10.

\input{sections/introduction}
\input{sections/resources}
\input{sections/strength}
\input{sections/galois}
\input{sections/decision}
\input{sections/counting}
\input{sections/applications}

\section*{Declaration of AI Assistance}

ChatGPT (OpenAI) assisted with early mathematical
exploration, development and reconstruction of proofs,
internal mathematical audits, computational checks,
literature research, drafting and language revision,
and preparation of the LaTeX manuscript.

\bibliographystyle{plainnat}
\bibliography{references}
\end{document}

%% file: notation.tex
\newcommand{\F}{\mathbb F_2}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Bzero}{\mathsf B_0}
\newcommand{\Bfull}{\mathsf B}
\newcommand{\EA}{\mathrm{EA}}
\newcommand{\Pow}{\operatorname{Pow}}

\newcommand{\Indset}{\mathsf{Ind}_{\mathrm{set}}}
\newcommand{\Sep}{\mathsf{Sep}_2}
\newcommand{\Lift}{\mathsf{Lift}_2}
\newcommand{\LiftSupp}{\mathsf{Lift}^{\mathrm{supp}}_2}
\newcommand{\DA}{\mathsf{DA}_2}
\newcommand{\Alt}{\mathsf{Alt}_2}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\Span}{span}
\DeclareMathOperator{\wt}{wt}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Spec}{Spec}

\newcommand{\full}{z_{\mathrm{full}}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

%% file: sections/introduction.tex
\section{Introduction}\label{sec:intro}

Given a subspace \(W\leq\F^n\), a linear form \(\lambda\colon W\to\F\) and a set \(I\) of coordinates, ask whether there is a vector \(\alpha\) supported in \(I\) such that \(\ip{\alpha}{w}=\lambda(w)\) for every \(w\in W\). A vector \(w\in W\) whose projection to \(I\) is zero and whose label \(\lambda(w)\) is one certifies impossibility. For example, allow only the first coordinate and prescribe the labels \(0,1\) on the rows \((1,0),(1,1)\), respectively. Both rows have the same allowed coordinate. Their sum \((0,1)\) has label one and certifies that no supported representative exists. In ordinary finite-dimensional linear algebra the absence of such a certificate lets the form factor through the projection of \(W\) to \(I\). Extending the resulting form on the image proves sufficiency.

This alternative can be expressed using an involution. Take all pairs \((\alpha,\beta)\) such that \(\alpha\) represents \(\lambda\), with \(\beta\) an arbitrary second vector. For a set \(J\) of forbidden coordinates, translate \(\beta\) by the restriction of \(\alpha\) to \(J\), leaving \(\alpha\) unchanged. A fixed point records a representative supported outside \(J\). The certificate in the preceding paragraph tests whether such a fixed point can exist. The second vector is useful because quadratic Galois actions on characters of elliptic \(2\)-torsion have exactly this translation form.

The existence question has a separate meaning over weak arithmetic. A model can have a length \(n\) which is finite in the model and infinite from outside it. A subspace and the graph of a form may be available in the set sort, while a proposed representative must be a single number coding \(n\) bits. We work in two-sorted Henkin expansions of \(I\Delta_0\) and elementary arithmetic, with bounded comprehension and numerical induction. Given the single witness \(\Pow(n,Q)\) for \(Q=2^n\), we prove that membership induction with set parameters up to \(n\) is equivalent to separation, unrestricted lifting, supported lifting and numerical double annihilation, all at that same length. The proof builds one representative prefix at a time. The reverse implication starts with an available cut and builds a subspace containing every coordinate vector and omitting the full mask. The same construction gives a form for which neither a coded fixed point nor a negative certificate exists. The arithmetic results use the bounded power graph and cut construction of \citet[Sections 2 and 3.1 and Appendix A]{calderon26}.

In standard finite dimension, let \(E_i\) have equation \(y^2=x(x^2-d_i)\) over a field \(K\) of characteristic different from two. The \(2\)-torsion in each factor has a distinguished point \((0,0)\) and a generator with first coordinate \(\sqrt{d_i}\). A sign change of the square root adds the distinguished point to that generator. On characters this adds one character coordinate to the other. Thus the binary fibre is the set of geometric points of a finite \'etale fibre \(Y\) of character restriction, with the involutions given by quadratic signs. If the square classes are independent, one product at each dimension suffices for all instances and all masks \(J\). Under the same hypothesis, a supported representative gives a point over the field generated by the roots at the allowed coordinates, and the negative certificate rules out every point over that field. The construction takes place in ordinary algebra in standard finite dimension.

For any square classes, an active support \(S=\supp(\alpha)\) gives a residue field \(K(\sqrt{d_i}:i\in S)\). Its degree is the power of two determined by the dimension of the span of the active square classes. The orbit calculation also gives the number of closed points supplied by each \(\alpha\). It distinguishes the least field of a fixed geometric point from the potentially incomparable inclusion-minimal fields over which the fibre has a point. With independent classes the least extension degree is \(2^s\), where \(s\) is the least weight in the syndrome class of the prescribed labels. The computational results use a rational family described by its factors and a binary constraint matrix. Bounded-degree existence is NP-complete in that presentation. The closed-point degrees with their multiplicities recover the full weight enumerator. Counting fields or closed points of a specified degree yields two \(\#\mathrm P\)-complete functions under polynomial-time Turing reductions. The reduction from the binary permanent preserves the count for fields, and a known multiplicity converts the closed-point count.

The distinction between relational data and a numerical output places the arithmetic theorem alongside work on finite algebra in weak theories. For example, \citet{soltyscook} study matrix identities and feasible proofs in theories of matrix algebra, and \citet[Corollary 1.6]{downeyetal} measure the strength of finding subspaces in countable vector spaces over a reverse-mathematical base. \citet[Section~5.2.1 and Theorem~5.2.10]{ojakian} proves the modular dimension principle in \(V^1\) for coded matrices over prime fields. The induction formula quantifies over set codes for a spanning list and coefficient vectors. Here the inputs are a relational subspace and label graph, and the existence of a numerical representative at a guarded length characterizes membership induction at that length. The geometric calculation uses the classical actions on \(2\)-torsion, Kummer theory and the finite \'etale correspondence. The computational classifications use the classical syndrome problem \citep{berlekamp} and the binary permanent \citep{valiant}. The results below specify how the same binary constraints give either type of witness, and how the geometric fibre records their costs.

Section~\ref{sec:resources} gives the support criterion and the arithmetic resources for it. Section~\ref{sec:strength} proves the exact equivalences and fixed-point alternative. Sections~\ref{sec:galois}--\ref{sec:counting} establish the geometric realization, its orbit and degree formulas, and the complexity results. Section~\ref{sec:local} applies the support criterion over completions of \(\Q\).

%% file: sections/resources.tex
\section{Binary Lifting and Arithmetic Resources}\label{sec:resources}

\subsection{The support criterion in finite dimension}\label{sec:classical}

For \(V=\F^n\) use the coordinate pairing
\(\ip{y}{x}=\sum_{i<n}y_i x_i\) in \(\F\). For \(I\subseteq\{0,\ldots,n-1\}\), write \(\pi_I\) for the projection that retains coordinates in \(I\) and puts zero in the others. Its image \(V_I\) is the coordinate subspace supported in \(I\). In particular \(\pi_I\) takes values in \(V\), and when \(y\in V_I\) we have
\begin{equation}\label{eq:support-pairing}
     \ip{y}{x}=\ip{y}{\pi_I(x)} .
\end{equation}

\begin{proposition}[Classical supported extension]\label{prop:classical}
Let \(W\leq V\) and let \(\lambda\colon W\to\F\) be linear. There is a \(y\in V_I\) with \(\ip{y}{w}=\lambda(w)\) for all \(w\in W\) if and only if
\[
       \lambda\big|_{W\cap\ker\pi_I}=0 .
\]
\end{proposition}

\begin{proof}
Equation~\eqref{eq:support-pairing} gives necessity. For sufficiency, if two vectors of \(W\) have the same projection, their sum belongs to \(W\cap\ker\pi_I\), so their labels agree. Consequently \(\lambda\) descends to a linear form on \(\pi_I(W)\). Extend a basis of \(\pi_I(W)\) to a basis of \(V_I\) and assign zero on its additional basis vectors. The resulting form on \(V_I\) is represented by the vector in \(V_I\) whose coordinates are its values on the allowed coordinate vectors. Pulling back to \(W\) gives the required equations.
\end{proof}

The proposition uses the classical extension and coordinate representation of finite-dimensional linear forms \citep[Sections 3.A and 3.F]{axler}. A basis of the projected subspace is convenient when that subspace is given by a finite table. The arithmetic proof in Section~\ref{sec:prefix} instead maintains one mask satisfying the equations on a prefix. Each step uses, at most, one pivot and its label. This permits a bound on the witnesses throughout the induction.

\subsection{Number and set sorts}\label{sec:bases}

The number language of \(\Bzero\) is \(0,S,+,\cdot,<\). Its first sort satisfies \(I\Delta_0\), with induction for bounded formulas of this numerical language with number parameters. We write \(1=S0\), \(k+1=Sk\) and \([h]=\{i:i<h\}\). We use the discretely ordered semiring laws and division with remainder of \(I\Delta_0\). For division of \(a\) by \(u>0\), bounded numerical minimization gives the greatest \(b\le a\) with \(bu\le a\), and the remainder is \(a-bu<u\). Difference notation is used only where the existence of the difference is guaranteed by order. The theory \(\Bfull\) has the same two sorts and has \(\EA=I\Delta_0(E)\) as its number theory, with \(E(0)=1\), \(E(k+1)=2E(k)\), and numerical bounded induction in the language with \(E\).

A model has the form \((\mathcal M,\mathcal S)\), with number variables ranging over \(\mathcal M\) and set variables ranging over a specified family \(\mathcal S\subseteq\mathcal P(\mathcal M)\). The set language has membership and extensional equality. If \(\varphi\) has parameters of either sort and its quantifiers are all bounded number quantifiers, the theories have the universal closure of
\begin{equation}\label{eq:comp}
\forall h\,\exists X\,\forall i\
   (i\in X\ \longleftrightarrow\ i<h\ \land\ \varphi(i)).
\end{equation}
This is bounded comprehension. We call a set \emph{available} if it belongs to \(\mathcal S\). Its trace on a bounded interval is available by~\eqref{eq:comp}. Since the semantics is Henkin, the set sort can be smaller than the full power set. Even with the full power set, a trace on an internally finite interval may lack a number code. Induction with set parameters is a further principle. In particular an induction formula that tests membership in a relational subspace falls outside numerical induction. These bases and the distinction between traces and masks are those of \citet[Sections 2.1--2.2]{calderon26}.

\subsection{The length guard}\label{sec:guard}

In \(\Bzero\), fix \(n,Q\) and assume \(\Pow(n,Q)\), using the bounded graph in \citet[Appendix A]{calderon26}. A guarded assertion is universally quantified in \(n,Q\) with this graph in its antecedent. In \(\Bfull\) take \(Q=E(n)\). We use \(2^n\) for the value supplied in either setting.

For clarity, the graph uses the bounded predicate \(P_2(u)\) that \(u\ge 1\) has no odd divisor greater than one. For \(u>0\), let \(b(a,u)\) be the parity-one test on the quotient of \(a\) by \(u\). A \emph{mark} is a \(P_2\)-value \(u\) with a witness \(u\le a<2u\) for which \(b(a,u)\) holds, \(b(a,1)\) fails, and \(b(a,2)\) holds. At each \(P_2\)-value \(2<v\le a\), require \(b(a,v)\) exactly when \(v=w^2\) for a \(P_2\)-value \(w\) with \(b(a,w)\). The first mark is \(2\) and the successor mark is \(u^2\). For \(\Pow(h,Z)\) require \(Z\ge 1\), a mark \(Z<U\le (Z+1)^2\), and three integers below \(U^2\). At each mark \(u\le U\) their respective digits \((b_u,c_u,z_u)\) are the remainders modulo \(u\) of the quotients by \(u\). The graph requires
\begin{equation}\label{eq:power-rec}
(b_2,c_2,z_2)=(1,0,1),\qquad
 b_{u^2}=2b_u,\qquad
 (c_{u^2},z_{u^2})\in\{(c_u,z_u),(c_u+b_u,uz_u)\}
\end{equation}
for the consecutive rows, and \((c_U,z_U)=(h,Z)\). All tests on marks, digits and transitions expand into bounded numerical formulas. See \citet{pudlak,buss} for the bounded arithmetic background.

The bounded numerical proofs in the cited appendix show that the graph is functional, agrees with \(E\) in \(\EA\), and supplies unique \(q_k\le Q\) with \(\Pow(k,q_k)\) for \(k\le n\). The consecutive values satisfy \(q_0=1\), \(q_{k+1}=2q_k\) for \(k<n\), and \(q_k\ge k+1\). Also \(2q_i\) divides \(q_k\) for \(i<k\). In that proof the \(P_2\)-values below a mark are enumerated increasingly by the attainable last pairs. The passage from \(u\) to \(u^2\) enumerates the old values followed by their products by \(u\), using the two choices in~\eqref{eq:power-rec}. The enumerations agree where their ranges overlap. These facts yield the predecessor and successor laws and the product law on available powers \citep[Appendix A.2--A.3]{calderon26}. In a formula below, a \(q_k\) abbreviates a witness bounded by \(Q\) to the graph at \(k\). When \(Z\le Q\), the outer mark and the codes in the graph have bounds \((Q+1)^2\) and \((Q+1)^4\), respectively.

\subsection{Numerical vector operations}\label{sec:masks}

Write \(V_k=[q_k]\) for \(k\le n\). The bit \(x_i\) of \(x<Q\) at \(i<n\) is the parity of the quotient of \(x\) by \(q_i\). For example, the predicate \(x_i=1\) can be written as
\begin{equation}\label{eq:bit}
 \exists q_i\le Q\,\exists a\le x\,\exists v<q_i\
 \bigl(\Pow(i,q_i)\ \land\ x=(2a+1)q_i+v\bigr).
\end{equation}
Write \(e_i=q_i\) for the mask supported at coordinate \(i\) and \(\full=Q-1\) for the full mask. For two masks, \(x\oplus y\) denotes bitwise XOR and \(x\cap y\) bitwise intersection. Complements are relative to \([n]\). We write \(I\) both for a mask \(I<Q\) and for its set of coordinates, and set \(\pi_I(x)=I\cap x\). A mask \(y\) is supported in \(I\) when \(\pi_I(y)=y\).

\begin{lemma}[Bit prescriptions and parity histories]\label{lem:resources}
Under the guard, every bounded numerical prescription of the \(k\) bits of a mask has a unique realization below \(q_k\), for \(k\le n\). In particular the above mask operations are total and bounded, and their Boolean identities hold in the base. The scalar product, defined by a bounded parity history, is symmetric and additive in both variables with respect to \(\oplus\). It satisfies \(\ip{y}{e_i}=y_i\) and~\eqref{eq:support-pairing}.
\end{lemma}

\begin{proof}
For a fixed bounded numerical prescription, use numerical induction with an existential witness \(a<q_k\) to obtain each prefix of the answer. The empty prefix is \(0\). At step \(k<n\), retain \(a\) or use \(a+q_k\) according to the bit at \(k\). The latter is below \(q_{k+1}\). The earlier bits are unchanged since \(2q_i\mid q_k\) for \(i<k\). Conversely, a code below \(q_{k+1}\) is its remainder below \(q_k\) plus either \(0\) or \(q_k\). This decomposition proves uniqueness by numerical induction on \(k\), quantifying over two candidate codes bounded by \(Q\). It also shows that \(e_i\) has just its designated bit and that the all-ones prefix is \(q_k-1\). The operations arise by applying this prescription to the relevant numerical truth tables. Their identities follow by testing the bits and then using uniqueness. In particular \(V_k\) consists of the masks with zero bits at every coordinate \(i\) with \(k\le i<n\).

For \(x,y<Q\), a history through \(k\) coordinates is a mask \(H<q_k\). At position \(i<k\) it records the partial parity \(p_i\) through that coordinate. Use the bounded relations
\[
 p_0=x_0y_0,\qquad p_i=p_{i-1}\oplus(x_i y_i)\quad (0<i<k)
\]
when those positions exist. The bit operations on labels \(0,1\) are operations in \(\F\). The empty history is \(0\). At step \(k\), append the updated parity with the place value \(q_k\). The recurrence involves only numbers and fixed numerical parameters. Numerical induction gives a history below \(q_k\) at each step, and comparison of two such recurrences and bit uniqueness give its uniqueness. Take \(\ip{x}{y}\) to be the last bit at \(k=n\), with value \(0\) when \(n=0\).

For symmetry the recurrences for \((x,y)\) and \((y,x)\) have identical summands. For additivity in the first variable, the summand for \((x\oplus x',y)\) is the XOR of the summands for \((x,y)\) and \((x',y)\). Comparing their histories proves by numerical induction that every partial parity is the XOR of the two corresponding parities. Symmetry gives the other additivity. With \(e_i\) only the \(i\)-th summand can contribute. If \(y\) is supported in \(I\), replacing \(x\) by \(I\cap x\) leaves each product bit unchanged. Thus all the asserted identities follow by numerical induction alone.
\end{proof}

\subsection{Relational data and bounds}\label{sec:relational}

A subspace \(W\le V_n\) in the two-sorted theories is an available subset of \(V_n\) containing \(0\) and closed under binary XOR. A form on \(W\) is a total functional graph on \(W\) with value in \(\F\), available in the set sort and additive for binary XOR. We represent the graph of \(\lambda\) by the positions \(2x+b<2Q\) for \(x\in W\) and \(b\in\{0,1\}\). The notation \(\lambda(x)=b\) abbreviates membership at that position. We write \(\ip{y}{x}=\lambda(x)\) for the assertion that the graph has the computed product as label at \(x\). Additivity gives \(\lambda(0)=0\). For any numerical \(y<Q\), bounded comprehension supplies a graph on \(W\) of the form \(x\mapsto\ip{y}{x}\). Existence of an available graph is the data of the lifting problem. A numerical representative is an additional witness.

The bounds used below are listed in Table~\ref{tab:resources}. In particular the formula testing that a prefix \(y\) represents a form on a restricted domain has bounded numerical quantifiers and may have set parameters. We represent its truth values up to endpoint \(n\) by comprehension on \([n+1]\). The index \(n\) itself is part of this trace. Comprehension does not produce a mask coding the trace.

\begin{table}[tbp]
\centering\small
\caption{Resources under the single length guard \(\Pow(n,Q)\).}\label{tab:resources}
\begin{tabularx}{\textwidth}{@{}lX@{}}
\toprule
Object & Bound or representation \\
\midrule
Vectors and prefix pivots & \(x<Q\), a prefix \(x<q_k\), and a pivot \(q_k\le x<q_{k+1}\) for \(k<n\). \\
Masks and unit vectors & \(I,J<Q\), \(e_i=q_i\) for \(i<n\), and \(\full=Q-1\). \\
Bit tests & \(q_i\le Q\), \(a\le x\), \(v<q_i\) in~\eqref{eq:bit}. \\
XOR, intersection and projection & The output prefix is below \(q_k\). Its next value \(a\) or \(a+q_k\) is below \(q_{k+1}\). \\
Parity histories & One number \(H<q_k\) for a history through \(k\) coordinates. \\
Scalar products & A bit \(b<2\) and a history \(H<Q\), with the empty-length value \(0\). \\
Subspaces and form graphs & Available traces on \([Q]\) and \([2Q]\), respectively. \\
Induction endpoints & For \(k\le n\), use the trace on \([n+1]\) and the same bound \(q_k\le Q\). \\
Fibre pairs & Two number variables \(\alpha,\beta<Q\). \\
Power graph auxiliaries & For \(q_k\le Q\), marks at most \((Q+1)^2\) and codes below \((Q+1)^4\). \\
\bottomrule
\end{tabularx}
\end{table}

In particular several bounded variables can be used side by side in a formula. The pair \((\alpha,\beta)\) is handled in that way. Neither its use nor the introduction of the projected form requires an additional exponentiation witness.

%% file: sections/strength.tex
\section{Fixed Points and Exact Logical Strength}\label{sec:strength}

\subsection{Principles at a fixed length}\label{sec:principles}

Fix \(n,Q\) as in Section~\ref{sec:guard}. Subspaces and forms below have the relational presentation of Section~\ref{sec:relational}, and \(I\) always ranges over numerical masks. Define the following principles at length \(n\).

\begin{definition}[Local principles]\label{def:local}
The assertion \(\Indset(n)\) states that every available \(X\) satisfying
\[
 0\in X,\qquad
 \forall k<n\ (k\in X\ \Longrightarrow\ k+1\in X)
\]
has \(n\in X\). The assertion \(\Sep(n)\) states that for every \(W\le V_n\) and \(z\in V_n\setminus W\) there is a \(y<Q\) with
\[
 \ip{y}{w}=0\quad(w\in W),\qquad \ip{y}{z}=1 .
\]
The assertion \(\Lift(n)\) states that every form \(\lambda\) on every \(W\) has a representative \(y<Q\). The assertion \(\LiftSupp(n)\) states that for every \(W,\lambda,I\), if \(\lambda\) vanishes on \(W\cap\ker\pi_I\), there is a \(y<Q\) supported in \(I\) which represents \(\lambda\).
Finally \(\DA(n)\) states that \(W=W^{\perp\perp}\) for every such \(W\), where
\[
 W^\perp=\{y<Q:\forall w<Q\ (w\in W\ \Longrightarrow\ \ip{y}{w}=0)\}.
\]
\end{definition}

All quantification over available sets in Definition~\ref{def:local} is Henkin quantification. Each annihilator uses the numerical pairing on the same \(V_n\). It is an available set by bounded comprehension, and a subspace by Lemma~\ref{lem:resources}. Membership induction up to \(n\) also yields any bounded induction instance up to \(n\) with parameters of either sort by applying it to the available trace of the formula on \([n+1]\). The reverse implication follows from the bounded formula \(k\in X\).

\begin{theorem}[Guarded equivalence]\label{thm:strength}
Over \(\Bzero\), under \(\Pow(n,Q)\), the five principles
\[
 \Indset(n),\qquad \Sep(n),\qquad \Lift(n),\qquad
 \LiftSupp(n),\qquad \DA(n)
\]
are equivalent. They are also equivalent over \(\Bfull\) with \(Q=E(n)\). The sufficient induction instance uses endpoint \(n\).
\end{theorem}

\subsection{Factorization and prefix lifting}\label{sec:prefix}

Assume \(\Indset(n)\), and take data \(W,\lambda,I\) for \(\LiftSupp(n)\). Put \(W'=\pi_I(W)\). For \(x<Q\) its membership has the bounded definition
\[
 x\in W'\ \longleftrightarrow\ \exists w<Q\ (w\in W\ \land\ \pi_I(w)=x).
\]
The map \(\pi_I\) is additive, so \(W'\) is a subspace. Equal projections of two elements of \(W\) give a sum in \(W\cap\ker\pi_I\), where \(\lambda\) vanishes. Thus the label is constant on the corresponding preimages. Define \(\lambda'\) on \(W'\) by
\[
 \lambda'(x)=b\ \longleftrightarrow\
 \exists w<Q\ (w\in W\ \land\ \pi_I(w)=x\ \land\ \lambda(w)=b).
\]
With \(b<2\), comprehension on \([2Q]\) supplies this graph. It is total, functional and additive on \(W'\), by the same kernel calculation and additivity. All the vectors of \(W'\) are supported in \(I\).

For \(k\le n\), consider the assertion
\begin{equation}\label{eq:invariant}
 P(k):\quad \exists y<q_k\
 \bigl(\pi_I(y)=y\ \land\
       \forall x<q_k\ (x\in W'\ \Longrightarrow\ \ip{y}{x}=\lambda'(x))\bigr).
\end{equation}
In the length-\(n\) pairing, the numbers \(x,y<q_k\) are its zero-extended prefixes. Thus \(P(k)\) is bounded using \(Q\) and the two available parameters. Since \(V_0=\{0\}\) and \(\lambda'(0)=0\), \(P(0)\) holds with \(y=0\).

Fix \(k<n\) and a witness \(y\) to \(P(k)\). The new part of the domain at step \(k+1\) is \(W'\cap[q_k,q_{k+1})\). If this set is empty, \(y\) still works. Otherwise let \(x_0\) be a vector in it. Its \(k\)-th bit is one, so \(k\) belongs to \(I\). Set
\begin{equation}\label{eq:update}
 t=\lambda'(x_0)\oplus\ip{y}{x_0},\qquad y'=y+tq_k .
\end{equation}
Since \(y<q_k\) and \(t\in\{0,1\}\), this changes only the \(k\)-th bit and keeps \(y'<q_{k+1}\) supported in \(I\). At \(x_0\), adding \(t\) to the scalar product gives the required label. On \(W'\cap V_k\), the new bit has zero contribution, so every old equation remains valid. If \(x\in W'\cap[q_k,q_{k+1})\), then \(x\oplus x_0\in W'\cap V_k\), because the \(k\)-th bits cancel and all higher bits are zero. The equation at \(x_0\) and the equation at \(x\oplus x_0\) give the one at \(x\) by additivity of the form and pairing. This proves the step \(P(k)\Rightarrow P(k+1)\) in the base theory. Selecting a pivot is a use of its existence inside this step. No sequence of pivots is required.

By bounded comprehension the trace of \(P\) on \([n+1]\) is available. Apply \(\Indset(n)\) to this trace and obtain \(P(n)\). The resulting mask represents \(\lambda'\) on \(W'\) and, by~\eqref{eq:support-pairing} and the definition of \(\lambda'\), also \(\lambda\) on \(W\). This inference from the trace is the use of induction with set parameters. The factorization, each update, and the pairing identities used in the update are available in the base.

\subsection{Separation, double annihilation and reversal}\label{sec:cut}

The full mask in \(\LiftSupp(n)\) gives \(\Lift(n)\), since the kernel of its projection is \(\{0\}\). For \(z\notin W\), the two available sets \(W\) and \(z\oplus W\) are disjoint. Their union
\begin{equation}\label{eq:coset}
 U=W\cup(z\oplus W)
\end{equation}
is a subspace. Indeed the sum of two elements of the same coset lies in \(W\), and the sum of elements of different cosets lies in \(z\oplus W\). The hypotheses on \(W\) and the XOR identities suffice for these assertions. The label which is zero on \(W\) and one on \(z\oplus W\) is available by bounded comprehension, with graph bound \(2Q\). The coset sum rule proves its additivity. Applying \(\Lift(n)\) gives a representative vanishing on \(W\) and taking value one at \(z\). This proves \(\Sep(n)\).

Symmetry gives \(W\subseteq W^{\perp\perp}\) in the base. For \(z\notin W\), the assertion \(z\notin W^{\perp\perp}\) says that \(\ip{y}{z}\neq 0\) for some \(y\in W^\perp\), and this value is then one. Therefore \(\Sep(n)\) and \(\DA(n)\) are equivalent in the base.

For the reversal, suppose \(X\) witnesses failure of \(\Indset(n)\), so \(n>0\) and \(n\notin X\). Following \citet[Lemma 3.1]{calderon26}, form the available trace
\begin{equation}\label{eq:cut}
 C=\{k<n:\forall j\le k\ (j\in X)\}.
\end{equation}
It is initial and contains \(0\). If \(k\in C\), the successor premise of the failed induction gives \(k+1\in X\). Since \(n\notin X\), we have \(k+1<n\). Hence \(k+1\in C\). Define by bounded comprehension
\begin{equation}\label{eq:wc}
 W_C=\{x<Q:\exists k<n\
       (k\in C\ \land\ \forall i<n\ ((i\in C\ \land\ k\le i)\Rightarrow x_i=0))\}.
\end{equation}
The zero mask belongs to \(W_C\) with threshold \(0\). If \(x,y\in W_C\), the larger of their two thresholds belongs to \(C\) and is a threshold for \(x\oplus y\). This gives binary closure. When \(i\in C\), the threshold \(i+1\in C\) works for \(e_i\). When \(i\notin C\), threshold \(0\) works for \(e_i\). On the other hand for any proposed threshold \(k\in C\), the \(k\)-th bit of \(\full\) is one. Thus \(\full\notin W_C\).

Every \(y\in W_C^\perp\) has \(\ip{y}{e_i}=0\) at all \(i<n\). All its bits are zero and \(y=0\). Consequently \(W_C^\perp=\{0\}\) and \(W_C^{\perp\perp}=V_n\). The pair \(W_C,\full\) refutes separation and the double-annihilator identity. In terms of forms, \eqref{eq:coset} with \(W=W_C\) and \(z=\full\) supplies an available additive label on \(U\). It vanishes on each \(e_i\) and has value one on \(\full\). A numerical representative would have every bit zero, which would give value zero at \(\full\). The form is therefore unrepresented. The reversal uses closure under a binary sum, just as required in the definition of a relational subspace. It makes no inference about closure under a sequence of sums whose length can be infinite externally. The reversal and the preceding implications prove Theorem~\ref{thm:strength}.

At \(n=0\) the guard yields \(V_0=\{0\}\) and every assertion in the theorem holds directly. The empty mask \(I=0\) makes the kernel of \(\pi_I\) all of \(V_n\), so the hypothesis of supported lifting then says \(\lambda=0\), represented by \(0\). For a fixed standard number \(a\) of allowed coordinates, one can also verify supported lifting in the base for supports given by lists of length \(a\). The projected domain has at most \(2^a\) candidate bit patterns in those positions. One can use a finite case distinction in the metatheory on their memberships and labels, apply Proposition~\ref{prop:classical} on those positions, and encode the selected output bits by Lemma~\ref{lem:resources}. Each case is a finite derivation with bounded tests, even when the coordinate indices are nonstandard. The theorem concerns the assertion for arbitrary internally finite supports and arbitrary available subspaces.

\begin{corollary}[Global form over \(\Bfull\)]\label{cor:global}
The universal closures over \(n\) of the five principles of Theorem~\ref{thm:strength} are equivalent. The universal closure of \(\Indset(n)\) is equivalent to the bounded induction schema with set parameters.
\end{corollary}

\begin{proof}
Use \(Q=E(n)\) at each length. For any bounded formula with set parameters, comprehension on \([n+1]\) lets the membership principle prove the induction instance at endpoint \(n\). Conversely the schema applies to membership itself.
\end{proof}

\subsection{The fixed-point alternative}\label{sec:alternative}

Use the numerical fibre and maps
\begin{align}
 F(W,\lambda)
   &=\{(\alpha,\beta)\in V_n^2:
       \forall w\in W\ (\ip{\alpha}{w}=\lambda(w))\},\label{eq:fibre}\\
 T_J(\alpha,\beta)
   &=(\alpha,\beta\oplus(J\cap\alpha)),\label{eq:involution}
\end{align}
where \(J\) is the complement of the allowed mask \(I\). A pair is expressed by separate number variables. The map preserves \(F(W,\lambda)\) because the first coordinate is unchanged. Applying \(T_J\) twice adds the same mask twice, giving the identity. A point of \(F(W,\lambda)\) is fixed if and only if \(J\cap\alpha=0\), which is equivalent to \(\pi_I(\alpha)=\alpha\). Every supported representative supplies the fixed pair \((\alpha,0)\), and every fixed pair supplies the representative in its first coordinate.

\Needspace{10\baselineskip}
\begin{theorem}[Exhaustiveness of the alternative]\label{thm:alt}
Under the same guard and in the same bases as Theorem~\ref{thm:strength}, the following witnesses are incompatible for any \(W,\lambda,I\):
\begin{enumerate}
\item A fixed point of \(T_J\) in \(F(W,\lambda)\).
\item A vector \(w\in W\) with \(\lambda(w)=1\) and \(\pi_I(w)=0\).
\end{enumerate}
The assertion \(\Alt(n)\) that at least one of them exists for every \(W,\lambda,I\) is equivalent to \(\Indset(n)\) at that length. Its universal closure over \(\Bfull\) is equivalent to global bounded induction with set parameters.
\end{theorem}

\begin{proof}
From a fixed point take its supported \(\alpha\). For a purported negative witness \(w\), equation~\eqref{eq:support-pairing} would give
\[
 1=\lambda(w)=\ip{\alpha}{w}=\ip{\alpha}{\pi_I(w)}=0 .
\]
This proves incompatibility in the base. Absence of a negative witness means precisely that \(\lambda\) vanishes on \(W\cap\ker\pi_I\), since the labels are binary. Under \(\LiftSupp(n)\) this yields a supported representative and hence a fixed point. Conversely apply \(\Alt(n)\) to any data satisfying the vanishing condition. A negative witness is impossible, so the first coordinate of the fixed point proves supported lifting. Theorem~\ref{thm:strength} and Corollary~\ref{cor:global} give the remaining equivalences.
\end{proof}

\begin{example}[Absence of both coded witnesses]\label{ex:double-failure}
Given a failure of induction at \(n\), take \(W_C\) from~\eqref{eq:wc} and the labelled space \(U=W_C\cup(\full\oplus W_C)\) from the reversal. Let \(I=\full\) and \(J=0\). Projection is the identity, so only \(w=0\) projects to zero, and its label is zero. The available form on \(U\) has no numerical representative by the unit-vector argument, so \(F(U,\lambda)\) is empty. In particular the involution has no coded fixed point.

For an explicit Henkin model, take the number sort of a nonstandard model of \(\mathrm{PA}\) with its definitional exponentiation and take the full external power set for the set sort. With \(n\) nonstandard and \(Q=E(n)\), the standard cut is available and witnesses failure of membership induction. The model satisfies \(\Bfull\) and its numerical reduct without \(E\), with the same set sort, satisfies \(\Bzero\) and the guard. Its interval \([n]\) is externally infinite. Binary closure of \(W_C\) therefore allows every \(e_i\) in the interval while excluding the internally full mask. In ordinary finite dimension the construction cannot start, since successor closure from \(0\) reaches every index up to \(n\).
\end{example}

%% file: sections/galois.tex
\section{Galois Realization on Elliptic \texorpdfstring{\(2\)}{2}-Torsion}\label{sec:galois}

\subsection{Torsion bases and the character fibre}\label{sec:cartier}

Let \(g\) be a standard nonnegative integer, \(K\) a field of characteristic different from two, \(K^s\) a separable closure, and \(G_K=\Gal(K^s/K)\). Fix \(d_i\in K^\times\) and \(s_i\in K^s\) with \(s_i^2=d_i\) for \(1\le i\le g\). Use the elliptic curves and product
\begin{equation}\label{eq:curves}
            E_i:\ y^2=x(x^2-d_i),\qquad A=\prod_{i=1}^g E_i .
\end{equation}
The cubic has the three distinct roots \(0,s_i,-s_i\). An affine singularity would have \(y=0\) and a repeated root of the cubic. The point at infinity \([0:1:0]\) is smooth, as the derivative of the homogeneous equation with respect to the last coordinate is nonzero there. The projective curve is thus a smooth plane cubic with the indicated \(K\)-rational origin.

On this model inversion sends \((x,y)\) to \((x,-y)\), so the nonzero \(2\)-torsion points are the three points with \(y=0\). Put \(e_i=(0,0)\) and \(f_i=(s_i,0)\) in the \(i\)-th factor, with origins in the other factors. They are distinct nonzero \(2\)-torsion points of that factor, and their sum is \((-s_i,0)\). The \(e_i,f_i\) are a binary basis of \(A[2](K^s)\). Define quadratic characters \(\chi_i:G_K\to\F\) by \(\sigma(s_i)=(-1)^{\chi_i(\sigma)}s_i\). Then
\begin{equation}\label{eq:torsion-action}
          \sigma(e_i)=e_i,\qquad
          \sigma(f_i)=f_i+\chi_i(\sigma)e_i .
\end{equation}
The span of the \(e_i\) is a distinguished constant subgroup. If \(d_i\) is a square, the two basis points in that factor are both rational. No independence assumption on the \(d_i\) is needed for~\eqref{eq:torsion-action}.

Take any subgroup \(W\) of the distinguished constant subgroup and a character \(\lambda:W\to\mu_2\). Using the fixed identification \(b\mapsto(-1)^b\) of the additive group \(\F\) with \(\mu_2(K)\), we use additive notation for character values and view \(W\le\F^g\) in the basis \(e_i\). Let \(A[2]^D=\underline{\operatorname{Hom}}(A[2],\mathbf G_m)\) denote the Cartier dual. Since \(A[2]\) is killed by \(2\), the characters take values in \(\mu_2\). The perfect equivariant Weil pairing \(A[2]\times A^\vee[2]\to\mu_2\) identifies \(A^\vee[2]\) with \(A[2]^D\) by evaluation in the first factor. For this product the identification also follows by taking the product of the pairings on the elliptic factors and using their principal polarizations \citep[Chapter III, Section 8]{silverman}. We use the Cartier dual and this choice of evaluation to specify precisely the character action.

Restriction gives \(A[2]^D\to W^D\). Denote its fibre over the \(K\)-rational character \(\lambda\) by
\begin{equation}\label{eq:geom-fibre}
                     Y=(A[2]^D\longrightarrow W^D)^{-1}(\lambda).
\end{equation}
The groups \(A[2]\), \(W\) and their character groups are finite \'etale. Here \(2\) is invertible in \(K\), and over \(K^s\) the group schemes and their character groups are constant groups of exponent two. Over \(K^s\), any character of \(W\) extends to the whole torsion space by ordinary linear algebra. Therefore \(Y\) is finite \'etale and geometrically nonempty. We use the equivalence between finite \'etale \(K\)-schemes and finite continuous \(G_K\)-sets, by taking \(K^s\)-points \citep[Lemma 58.2.2]{stacksEtale}.

\subsection{Quadratic signs and both witnesses}\label{sec:geom-alternative}

For a character \(\ell\in Y(K^s)\), set \(\alpha_i=\ell(e_i)\) and \(\beta_i=\ell(f_i)\) in \(\F\). The constraints on \(\alpha\) are exactly \(\ip{\alpha}{w}=\lambda(w)\) for \(w\in W\). Every compatible \(\alpha\) occurs, with all choices of \(\beta\). Thus these coordinates identify \(Y(K^s)\) with \(F(W,\lambda)\) from~\eqref{eq:fibre}, in dimension \(g\) and with the shifted coordinate indices. As \(\mu_2\) is constant, the character action in additive coordinates is
\[
 (\sigma\ell)(v)=\ell(\sigma^{-1}v).
\]
In particular, \(\alpha_i\) is unchanged, and \(\beta_i\) becomes \(\beta_i+\chi_i(\sigma^{-1})\alpha_i\). Since \(\chi_i(\sigma^{-1})=\chi_i(\sigma)\), the action is
\begin{equation}\label{eq:dual-action}
 \sigma(\alpha,\beta)=T_{J(\sigma)}(\alpha,\beta),\qquad
 J(\sigma)=\{i:\chi_i(\sigma)=1\}.
\end{equation}

We recall the signs in the quadratic case of Kummer theory \citep[Section 5]{milne} and \citep[Section 9.24]{stacksKummer}. Define
\[
 D=\Span_{\F}\{[d_i]:1\le i\le g\}\subset K^\times/K^{\times 2},
 \qquad P=K(s_1,\ldots,s_g).
\]
The extension \(P/K\) is finite Galois, since it is the splitting field of the polynomials \(X^2-d_i\). For a class in \(D\), a square root of a representative can be taken in \(P\). Its sign under \(\sigma\in\Gal(P/K)\) is independent of the root and of the representative, and is additive in the class. Therefore \(\Gal(P/K)\) maps into \(D^*=\operatorname{Hom}_{\F}(D,\F)\). This map is injective since the \(s_i\) generate \(P\). Its image is a subspace of \(D^*\), and its annihilator in \(D\) consists of classes whose roots are fixed by all of \(\Gal(P/K)\). Such roots belong to \(K\), so the annihilator is zero. Finite-dimensional duality gives the identification
\begin{equation}\label{eq:kummer}
                        \Gal(P/K)=D^*
\end{equation}
via these signs. In particular the sign vectors are exactly those respecting all the binary relations between the \([d_i]\).

\begin{theorem}[Uniform realization]\label{thm:realization}
In the above coordinates the action on the fibre is given by~\eqref{eq:dual-action}. Assume for the remainder of the theorem that the square classes
$[d_1],\ldots,[d_g]$ are independent. Then every $T_J$ is induced
by a Galois element on the same product $A$. For each allowed set
$I$, put $K_I=K(s_i:i\in I)$. Then \(Y(K_I)\) corresponds to the geometric points fixed by \(T_{I^c}\), namely the pairs for which \(\alpha\) is a compatible representative supported in \(I\). The negative alternative is certified by the same \(w\in W\) with \(\lambda(w)=1\) and \(\pi_I(w)=0\).
\end{theorem}

\begin{proof}
The action was computed in~\eqref{eq:dual-action}. Under independence, \eqref{eq:kummer} permits every assignment of signs to the \(s_i\). These automorphisms lift to \(G_K\). Over \(K_I\), the possible sign vectors are those which vanish on \(I\). If \(\alpha\) is supported in \(I\), all of these sign vectors fix every \((\alpha,\beta)\). Conversely the vector with a one at each index of \(I^c\) and zero on \(I\) fixes \((\alpha,\beta)\) only when \(\alpha\) vanishes on \(I^c\). Hence its fixed set agrees with the fixed set of the whole subgroup over \(K_I\). With the chosen separable closure, the latter set is \(Y(K_I)\).

If \(\lambda(w)=1\) and \(w\) vanishes on \(I\), any \(\alpha\) supported there pairs to zero with \(w\). Thus no point over \(K_I\) can give such an \(\alpha\). Conversely if \(Y(K_I)\) is empty, no compatible \(\alpha\) has support in \(I\), so Proposition~\ref{prop:classical} supplies a \(w\) as asserted. In the torsion subgroup, it is a product-coordinate vector of the distinguished rational points and its multiplicative label is \(-1\).
\end{proof}

Over \(\Q\), the first \(g\) primes are one choice of independent classes by their valuations. With this product fixed for the given \(g\), varying the subgroup \(W\) and its character realizes every standard finite-dimensional binary instance. The proof also identifies each positive witness (with arbitrary \(\beta\)) and each negative witness. Its algebraic input is ordinary finite-dimensional extension. The guarded theorem concerns internal lengths in the two-sorted structures, while Theorem~\ref{thm:realization} concerns standard finite products over fields.

\subsection{Orbits and residue fields}\label{sec:orbit}

For each compatible \(\alpha\), define
\begin{equation}\label{eq:rank-field}
\begin{split}
 S_\alpha&=\{i:\alpha_i=1\},\qquad
 D_\alpha=\Span_{\F}\{[d_i]: i\in S_\alpha\},\\
 r_\alpha&=\dim_{\F}D_\alpha,\qquad K_\alpha=K(s_i:i\in S_\alpha).
\end{split}
\end{equation}

\begin{theorem}[Orbit decomposition]\label{thm:orbits}
For arbitrary \(d_i\in K^\times\) in characteristic different from two,
\begin{equation}\label{eq:decomp}
             Y\simeq
             \coprod_{\alpha\ \mathrm{compatible}}
             \ \coprod_{h=1}^{2^{g-r_\alpha}}\Spec(K_\alpha).
\end{equation}
Each summand is one closed point, with residue degree \(2^{r_\alpha}\).
\end{theorem}

\begin{proof}
By~\eqref{eq:dual-action}, the stabilizer of \((\alpha,\beta)\) in \(G_K\) is
\(\bigcap_{i\in S_\alpha}\ker\chi_i\). Its image in \(D^*\) is the annihilator of \(D_\alpha\), and its fixed field in \(K^s\) is \(K_\alpha\). The index of the stabilizer is \(2^{r_\alpha}\) since the annihilator has codimension \(r_\alpha\). For fixed \(\alpha\), the translations partition the \(2^g\) values of \(\beta\) into orbits of that size, giving \(2^{g-r_\alpha}\) orbits. The finite \'etale correspondence assigns a summand with the fixed field of a stabilizer to each orbit. This is~\eqref{eq:decomp}.
\end{proof}

With dependent square classes, distinct values of \(\alpha\) can give the same field. The total number of summands with that field is the sum of the contributions over those values of \(\alpha\). For each \(\alpha\), its summands contribute \(2^g\) geometric points in total. Since there are \(2^{g-\dim W}\) compatible first coordinates, the degree of \(Y\) is \(2^{2g-\dim W}\).

\begin{corollary}[Existence over field extensions]\label{cor:extensions}
For any field extension \(L/K\), define \(I_L=\{i:d_i\in L^{\times 2}\}\). Then \(Y(L)\) is nonempty if and only if there is a compatible \(\alpha\) with \(S_\alpha\subseteq I_L\), or equivalently if some \(K_\alpha\) admits a \(K\)-embedding in \(L\).
\end{corollary}

\begin{proof}
A point over \(L\) selects a summand in~\eqref{eq:decomp} and a \(K\)-homomorphism from its field \(K_\alpha\) to \(L\). Such a homomorphism is injective and sends the designated roots to roots in \(L\). Conversely, embed \(K^s\) over \(K\) in an algebraic closure of \(L\). If each \(d_i\) with \(i\in S_\alpha\) has a square root in \(L\), the image of each \(s_i\) belongs to \(L\), since both signs belong to \(L\). This restricts the embedding of \(K_\alpha\) to one into \(L\). No finiteness, separability or normality of \(L/K\) is needed for the criterion.
\end{proof}

\subsection{Least fields of points and minimal fields of a fibre}\label{sec:fields}

For a fixed geometric point \(y=(\alpha,\beta)\), its least field of definition inside \(K^s\) is \(K_\alpha\), the fixed field of its stabilizer. Equivalently, the image of the residue field of the corresponding closed point under the embedding specified by \(y\) is \(K_\alpha\). The residue field itself is attached to the closed point. Several closed points may have isomorphic residue fields and a single closed point can have several geometric points above it.

For the fibre, the fields inside \(K^s\) over which at least one point is defined are the fields containing some \(K_\alpha\). A field is \emph{least} if it is contained in every field admitting a point. A field is \emph{minimal under inclusion} if it admits a point and no proper subfield containing \(K\) does. Such fields are exactly the inclusion-minimal members of the finite family of \(K_\alpha\). A field of \emph{minimum degree} minimizes the degree over \(K\). Every such field inside \(K^s\) is inclusion-minimal. The next examples distinguish the three conditions.

\begin{example}[Incomparable fields]\label{ex:incomparable}
Take \(K=\Q\), \(d=(2,3)\), and prescribe value one on \(W=\langle(1,1)\rangle\). The compatible first coordinates are \((1,0)\) and \((0,1)\). The fibre has two copies of \(\Spec\Q(\sqrt2)\) and two of \(\Spec\Q(\sqrt3)\). Both quadratic fields are minimal under inclusion, and they intersect in \(\Q\). The fibre has no rational point, so it has no least field of definition for the existence of a point.
\end{example}

For independent classes, \(K_S\subseteq K_T\) if and only if \(S\subseteq T\), by the sign criterion in~\eqref{eq:kummer}. Thus inclusion-minimal fields correspond to inclusion-minimal compatible supports. With three independent classes, the conditions
\(\alpha_1+\alpha_2=\alpha_1+\alpha_3=1\) have exactly the two supports \(\{1\}\) and \(\{2,3\}\). Both fields are inclusion-minimal, but their degrees are \(2\) and \(4\), respectively.

%% file: sections/decision.tex
\section{Minimum Degrees and Decision Complexity}\label{sec:decision}

\subsection{Degree and syndrome weight}\label{sec:min-degree}

Consider the finite \'etale fibre of Section~\ref{sec:galois}. Its minimum degree for the existence of a point is given by
\begin{equation}\label{eq:min-degree}
 \min_{\substack{L/K\ \mathrm{finite}\\ Y(L)\ne\varnothing}}[L:K]
    =2^{\min_{\alpha\ \mathrm{compatible}} r_\alpha}.
\end{equation}
In fact, if \(L/K\) is finite and \(Y(L)\ne\varnothing\), Corollary~\ref{cor:extensions} gives an embedding of some \(K_\alpha\) in \(L\), so \(2^{r_\alpha}\) divides \([L:K]\). Each \(K_\alpha\) itself realizes a point, which attains the minimum for a minimizing \(\alpha\). This argument includes finite extensions that are non-Galois or have an inseparable part. The index of \(Y\), the greatest common divisor of its closed-point degrees, equals this minimum since the degrees are powers of two. If \(\lambda=0\), the choice \(\alpha=0\) already gives a \(K\)-point. This covers \(W=0\), and when \(g=0\) the fibre is \(\Spec K\). A point over an odd-degree finite extension also implies the existence of a \(K\)-point by the divisibility just proved.

Let \(M\in\F^{r\times g}\) have rows the vectors of a basis of \(W\) in the distinguished coordinates, and let \(b\in\F^r\) be the column of labels under \(\lambda\). A column vector \(\alpha\) is compatible precisely when \(M\alpha=b\). In coding terminology the syndrome is \(b\), the code is \(\ker M\), and the compatible words form one coset of that code. Let \(\wt(\alpha)=|\supp(\alpha)|\) be the Hamming weight. With independent square classes, \(r_\alpha=\wt(\alpha)\), so~\eqref{eq:min-degree} becomes
\begin{equation}\label{eq:syndrome}
 \min_{\substack{L/K\ \mathrm{finite}\\Y(L)\ne\varnothing}}[L:K]
       =2^{s},\qquad
       s=\min\{\wt(\alpha):M\alpha=b\}.
\end{equation}
This is the minimum weight of a coset leader. The maximum of these minimum weights over all syndromes is the covering radius, since the distance of a word from the code is the least weight in its coset. The classical general decoding problem asks whether this minimum weight is below a given bound \citep[Section C]{berlekamp}. Equation~\eqref{eq:syndrome} realizes that optimization by the cost of a field extension in the family~\eqref{eq:curves}. For dependent classes the corresponding cost uses the rank \(r_\alpha\) in~\eqref{eq:min-degree}.

\begin{corollary}[Rank bound and rigidity]\label{cor:rank-rigid}
For a consistent system of rank \(r\), the minimum in~\eqref{eq:min-degree} is at most \(2^r\), with equality possible. With independent square classes, if \(s\) is as in~\eqref{eq:syndrome} and \(2s<d_{\min}(\ker M)\), the field of minimum degree inside \(K^s\) is unique. Here \(d_{\min}\) is the minimum Hamming weight of a nonzero codeword, with \(d_{\min}(\{0\})=\infty\).
\end{corollary}

\begin{proof}
Express \(b\) using a basis of \(r\) columns of \(M\). The corresponding solution has at most \(r\) active coordinates and their classes span a space of rank at most \(r\). Equality is attained by \(M=(\mathrm{Id}_r\mid 0)\) and \(b=\mathbf 1\) when the first \(r\) classes are independent, since all those coordinates must occur in every support. For rigidity, two distinct optimal words would have sum a nonzero word in \(\ker M\) of weight at most \(2s\), contradicting the distance hypothesis. The unique optimal word gives the unique field of minimum degree by Corollary~\ref{cor:extensions}. The multiplicity in~\eqref{eq:decomp} can still give several closed points with that field.
\end{proof}

\subsection{An explicit rational input family}\label{sec:encoding}

For the decision and counting problems fix \(K=\Q\) and use \(d_i=p_i\), the \(i\)-th prime in increasing order. An input has the explicit ordered list of the \(g\) equations \(y^2=x^3-p_i x\), a binary \(r\times g\) matrix \(M\) of full row rank, its binary syndrome \(b\) of length \(r\), and an integer \(k\) in binary with \(0\le k\le g\). The threshold for the decision problem is \(2^k\). The primes have independent classes by the valuations \(v_{p_i}\), and the factors specify their distinguished points \((0,0)\). Each row \(w\) specifies the sum of the distinguished points at its one coordinates. Full row rank makes the rows a basis of \(W\), and the syndrome assigns its labels. The equations specify the factors by their coefficients in the displayed form, with \(p_i\) written in binary. There is no explicit enumeration of the fibre in this presentation. The ordered list of factors determines \(g\) also when \(r=0\).

Use an ordinary binary encoding of lists, entries and dimensions with length delimiters, so a parser can compare asserted dimensions with the lists actually present. The first \(g\) primes can be constructed or verified by a sieve up to \(2(g+1)^2\). For \(g\ge6\), the bound \(p_g<g(\log g+\log\log g)\) of \citet[Theorem 3, (3.13)]{rosser} gives this bound. The first five primes satisfy it directly. Thus every coefficient \(p_i\) has \(O(\log(g+2))\) bits, and the displayed input can be written in
\[
 O\bigl(g\log(g+2)+rg+r+\log(g+2)\bigr)
\]
bits, with an additive constant at \(g=0\). The encoding uses fixed-width binary entries for \(M,b\) and length delimiters for the variable-length coefficients. Listing the equations explicitly bounds \(g\) by the input length. Even writing the threshold as the literal binary integer \(2^k\) would take only \(k+1\) bits.

Validity can be checked in polynomial time by matching the list shapes and dimensions before generating primes, comparing the coefficients with the verified prime list, testing the exponent range and computing row rank. Malformed inputs are rejected. If constraints are supplied with redundant rows, binary elimination converts a consistent system to an equivalent labelled row basis.

\begin{theorem}[Bounded-degree decision]\label{thm:np}
For the rational presentation of Section~\ref{sec:encoding}, deciding whether \(Y\) has a point over a finite extension of degree at most \(2^k\) is NP-complete under polynomial-time many-one reductions.
\end{theorem}

\begin{proof}
After checking validity, a certificate is a word \(\alpha\in\F^g\) with \(M\alpha=b\) and \(\wt(\alpha)\le k\). Both conditions can be checked in polynomial time. Equation~\eqref{eq:syndrome} proves that the certificate exists exactly for the positive instances.

For hardness, use Exact Cover by 3-Sets (X3C) \citep[Section~3.1.2 and Problem SP2]{gareyjohnson}. A valid instance gives an explicit universe of \(3k\) elements and a list of \(m\) triples. Let \(H\) be its \(3k\times m\) incidence matrix. Form the full row rank system
\begin{equation}\label{eq:x3c}
          M=[\,H\mid \mathrm{Id}_{3k}\,],\qquad
          b=\mathbf 1,\qquad g=m+3k .
\end{equation}
Use the first \(g\) prime factors in the rational presentation and degree exponent \(k\). The unit columns ensure full row rank for every incidence matrix \(H\), and hence the labels specified by \(b\) are consistent. All the output, including the factors, can be constructed in polynomial time in the explicit input length.

An exact cover selects \(k\) columns of \(H\) and produces syndrome \(b\). Conversely, suppose at most \(k\) columns sum to \(b\) in \(\F^{3k}\). If \(k>0\), count incidences as ordinary integers. Every row is odd, so it receives at least one incidence and the total is at least \(3k\). Each chosen column contributes at most three, hence the total is at most \(3k\). Equality forces exactly \(k\) chosen columns, every one of weight three, and one incidence per row. The unit columns have weight one and so cannot be chosen. The selected triples form an exact cover. At \(k=0\) the empty universe has the empty cover and the zero word realizes the vacuous syndrome. An invalid source string, if the reduction is taken on all strings, can be sent to the fixed negative instance \(g=r=1\), \(M=(1)\), \(b=1\), \(k=0\). This proves the many-one reduction and the theorem.
\end{proof}

%% file: sections/counting.tex
\section{Degree Distributions and Counting}\label{sec:counting}

\subsection{Recovering the weight enumerator}\label{sec:enumerator}

Suppose that the square classes are independent. For the consistent binary system \(M\alpha=b\) and each \(0\le j\le g\), set
\begin{equation}\label{eq:counts}
\begin{split}
 A_j&=\#\{\alpha\in\F^g:M\alpha=b,\ \wt(\alpha)=j\},\\
 N_j&=\#\{x\in Y_{\mathrm{cl}}:[\kappa(x):K]=2^j\},
\end{split}
\end{equation}
where \(Y_{\mathrm{cl}}\) denotes the set of closed points of \(Y\), and \(\kappa(x)\) is the residue field of \(x\).

\begin{proposition}[Degree distribution]\label{prop:enumerator}
The number of distinct residue fields of degree \(2^j\), up to \(K\)-isomorphism, is \(A_j\). The closed-point count and the Hamming weight enumerator of the syndrome class satisfy
\begin{equation}\label{eq:enum}
 N_j=2^{g-j}A_j,\qquad
 \mathrm{WE}_{M,b}(T)=\sum_{j=0}^g A_j T^j
                    =\sum_{j=0}^g \frac{N_j}{2^{g-j}}\,T^j .
\end{equation}
\end{proposition}

\begin{proof}
Under independence, distinct supports give distinct subfields \(K_\alpha\) of \(K^s\), by~\eqref{eq:kummer}. Each \(K_\alpha/K\) is Galois, so every \(K\)-embedding in \(K^s\) has image \(K_\alpha\). Consequently \(K\)-isomorphic fields among these subfields are equal. There is one compatible word for each of its supports, and its residue field has degree \(2^{\wt(\alpha)}\). Theorem~\ref{thm:orbits} gives \(2^{g-j}\) closed points for each word of weight \(j\). This proves both counts and~\eqref{eq:enum}.
\end{proof}

Each of those closed points corresponds to a Galois orbit of \(2^j\) geometric points. The set of occurring degrees gives the positions of the nonzero coefficients of the weight enumerator. The multiplicities of closed points give their values. In the dependent case one field can arise from multiple supports and its degree need not determine their weights. The decomposition~\eqref{eq:decomp} still gives the individual contributions to the closed-point count. The problem below concerns counting at specified degrees in the independent family. It differs in input and output from evaluating the weight enumerator of a linear code as in \citet[Theorem~1]{vyalyi}.

\subsection{Counting at a specified degree}\label{sec:count-functions}

Use the rational input presentation of Section~\ref{sec:encoding}, with the exponent \(j\) in place of the threshold \(k\). Define two functions on binary strings. On a valid input the first returns the number of \(K\)-isomorphism classes of residue fields of degree \(2^j\) occurring in \(Y\), with \(K=\Q\). The second returns the number of closed points whose residue degree is \(2^j\). Invalid inputs have value zero for each function. The exponent \(j\) is part of the input, and the empty list of factors with empty constraints is allowed.

\begin{theorem}[Counting complexity]\label{thm:counts}
Both functions are \(\#\mathrm P\)-complete under polynomial-time Turing reductions. The reduction from the \(0\)--\(1\) permanent to the residue-field count preserves the answer. The reduction from the permanent to the closed-point count uses one query followed by exact division by a specified power of two.
\end{theorem}

\begin{proof}
A polynomial-time counting machine checks validity and then guesses exactly \(g\) bits of \(\alpha\), accepting precisely when \(M\alpha=b\) and \(\wt(\alpha)=j\). By Proposition~\ref{prop:enumerator} this counts the distinct residue fields. For closed points it guesses \(g\) bits each for \(\alpha,\beta\), imposing the same checks and the extra condition
\begin{equation}\label{eq:canonical-beta}
                     \beta_i=0\quad\text{whenever }\alpha_i=1.
\end{equation}
Independence makes the translation group in~\eqref{eq:dual-action} the whole coordinate subspace supported in \(S_\alpha\). Each orbit for a fixed \(\alpha\) therefore contains exactly one \(\beta\) satisfying~\eqref{eq:canonical-beta}, obtained by setting the active coordinates to zero and keeping the others fixed. Each accepted branch of the machine then represents one closed point. Thus both functions belong to \(\#\mathrm P\).

For hardness let \(C\) be an \(m\times m\) binary matrix, viewed as the adjacency matrix of a bipartite graph with \(m\) vertices in each part. Its permanent is the number of perfect matchings, since a term of the permanent is one exactly for a selection of one edge in every row and every column. Let \(H\) have one column for each edge with a one at each of the edge's endpoints, and add the unit columns to form
\begin{equation}\label{eq:matching}
          M=[\,H\mid\mathrm{Id}_{2m}\,],\qquad
          b=\mathbf 1,\qquad
          j=m,\qquad g=|E|+2m.
\end{equation}
Use the rational curves determined by this \(g\). This is a valid input, because the unit columns ensure full row rank, and it has polynomial length in the size of the adjacency matrix.

Any perfect matching gives a compatible word of weight \(m\). Conversely, with \(m>0\), in any compatible word of weight \(m\) each of the \(2m\) rows receives at least one incidence, by odd parity. Each selected column contributes at most two incidences. The necessary equality of the total with \(2m\) forces every selected column to be an edge and every vertex to have exactly one incidence. This is a perfect matching. The bijection holds for \(m=0\) as well, with count one for the empty matching and the empty word. By Proposition~\ref{prop:enumerator} the residue-field answer is exactly \(\operatorname{per}(C)\). The closed-point answer is \(2^{g-m}\operatorname{per}(C)\), from which \(\operatorname{per}(C)\) is recovered by exact division. The factor and the answers have \(O(g+1)\) binary digits. The computations and the division take polynomial time. If needed, an invalid binary-matrix encoding can be sent to a valid instance of count zero, for example \(g=r=1\), \(M=(1)\), \(b=1\), \(j=0\). Since the binary permanent is \(\#\mathrm P\)-complete under polynomial-time Turing reductions \citep[Theorem 1]{valiant}, these transformations establish both hardness results under that notion.
\end{proof}

Thus the full enumerator can be recovered with \(g+1\) queries to either scalar function, using~\eqref{eq:enum} in the closed-point case. The exact-count transformation from the permanent concerns the residue-field function. The multiplicity in~\eqref{eq:enum} is essential to the transformation for closed points.

%% file: sections/applications.tex
\section{A Local--Global Example}\label{sec:local}

Let \(K\) be a number field and \(P/K\) the finite multiquadratic extension generated by the roots in Section~\ref{sec:geom-alternative}. At a finite place \(v\) unramified in \(P\), a decomposition group is cyclic and generated by the Frobenius at \(v\). Thus \(Y(K_v)\) is nonempty exactly when Frobenius fixes a point of \(Y(K^s)\), viewed as a set on which the decomposition group acts \citep[Section 2.1]{jahnel}. By~\eqref{eq:dual-action} the allowed coordinates are those with Frobenius sign zero. A certificate of failure at such a place is a \(w\in W\) of label one supported entirely in the sign-one coordinates. At any place one can instead use Corollary~\ref{cor:extensions} directly, by testing which \(d_i\) are squares in \(K_v\).

Over \(\Q\), take \(d_1=13,\ d_2=17,\ d_3=221=13\cdot17\) and prescribe \(\lambda(1,1,1)=1\) on \(W=\langle(1,1,1)\rangle\). The corresponding polynomial
\[
                      (X^2-13)(X^2-17)(X^2-221)
\]
is a classical intersective example \citep[Section 2.1]{lespencer}. Here the relation in square classes says \(\chi_3=\chi_1+\chi_2\), so no sign vector has all three entries one. The sole vector of label one, \((1,1,1)\), can obstruct only the all-ones sign. The unramified places therefore have a fixed point. Equivalently, at an odd prime outside \(13,17\), where the multiquadratic extension is unramified, both \(13\) and \(17\) are units, and if both are nonsquare residues then their product is square. In all cases a nonzero square root modulo that prime lifts to the completion by Hensel's lemma.

For the remaining checks, at \(13\) the residue \(17\equiv4\pmod {13}\) lifts to a square, and at \(17\) the residue \(13\equiv8^2\pmod {17}\) lifts. At the dyadic place \(17\equiv1\pmod 8\), so \(17\) is a square in \(\Q_2\). This follows also from Hensel's criterion applied to \(X^2-17\) at \(1\), where the valuation of the value is \(4>2v_2(2)\). At the real place every radicand is positive. Thus every completion has at least one active coordinate available. Over \(\Q\), none of the three radicands is a square. The empty allowed set admits no compatible word, and \(Y(\Q)\) is empty.

The compatible words are the three coordinate vectors and \((1,1,1)\). Each coordinate vector gives four closed points with the corresponding quadratic field. The full support has square-class rank two and gives two closed points with field \(\Q(\sqrt{13},\sqrt{17})\). In particular the fibre has degree \(3\cdot 4\cdot 2+2\cdot4=32\). This presents the classical square-class example as a character restriction fibre of elliptic \(2\)-torsion, with its local tests and its additional biquadratic components determined by the same support equations.